\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.12in]{geometry}
\usepackage[final]{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage{enumitem}
\setlist{leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Counting rational points in the\\ middle-third Cantor set}
\author{Mira}
\date{17 December 2026}
\hypersetup{pdfauthor={Mira},pdftitle={Counting rational points in the middle-third Cantor set}}
\begin{document}
\maketitle
\begin{abstract}
Let \(N_C(T)\) count the distinct rational points of the middle-third
Cantor set \(C\) with denominator at most \(T\) in lowest terms, and
put \(\kappa=\log_3 2\). For every \(\varepsilon>0\) we prove the bound
\(N_C(T)\ll_\varepsilon T^{\kappa+\varepsilon}\) conjectured by
Broderick, Fishman, and Reich. We also show that for each fixed
\(\rho>0\) and all sufficiently large \(T\) depending on \(\rho\),
\[
 N_C(T)\gg_\rho T^\kappa\log T\,\exp\big((\log\log T)^\rho\big).
\]
Thus no fixed power of \(\log T\) suffices as a correction to
\(T^\kappa\) in the upper bound. For every fixed \(0<\theta<1\), prescribing
the first \(d\le\theta\lfloor\log_3 T\rfloor\) ternary digits in
\(\{0,2\}\) preserves the lower bound up to a factor \(2^{-d}\)
for all sufficiently large \(T\), with threshold and constant depending on \(\rho,\theta\). For \(\tau\ge1\), the points of \(C\)
within \(q^{-\tau}\) of infinitely many distinct reduced fractions
\(a/q\in C\) form a set of Hausdorff dimension \(\kappa/\tau\).

For the upper bound we compare a purely periodic point with its
iterates under tripling at successive divisors of its period. This
splits the reduced denominator into factors. At each large step,
additive and entropy estimates jointly bound the number of choices
for the new factor and the corresponding displacement of the point.
For the lower bound we use a theorem of OpenAI on primes \(p\) for which \(p-1\) has
only small prime factors. These primes divide \(3^n-1\) along a
common progression of word lengths \(n\). By splitting a
repeating word into two halves, we bound the gain from cancelling
several primes at once.
\end{abstract}
\section{Introduction}

How many fractions in lowest terms with denominator at most \(T\)
belong to the middle-third Cantor set? Write \(C=\{\sum_{j\ge1} a_j3^{-j}:a_j\in\{0,2\}\}\) and
\(\kappa=\log 2/\log 3\). For \(T\ge2\), put
\[
 N_C(T)=\#\{a/q\in C:(a,q)=1,\ 1\le q\le T\}.
\]
We count each point once, including \(0\) and \(1\). The \(2^n\)
left endpoints at level \(n\) have denominators at most \(3^n\),
suggesting the exponent \(\kappa\). The separation bound for distinct
fractions of height at most \(T\) is only \(T^{-2}\), so packing in
\(C\) at this scale gives \(O(T^{2\kappa})\).

Counting periodic words presents a different difficulty. For example,
\(0.\overline{02}_3=2/(3^2-1)=1/4\) enters the count at \(T=4\),
although the repeating word gives denominator \(8\). Cancellation
can reduce the denominator substantially, so an upper bound must
also account for long words. Rahm, Solomon, Trauthwein, and
Weiss~\cite[\S6.2]{RSTW2020} explain how Bourgain's theorem bounds
the period under tripling of a Cantor point of reduced denominator
\(q>1\) coprime to \(3\) by
\(O_\delta(q^\delta)\) for every \(\delta>0\). Even this leaves too
many words to count individually. Our proof counts the possible
displacements of a point under tripling instead.

\begin{theorem}\label{thm:main}
For every \(\varepsilon>0\) one has
\[
                 N_C(T)\ll_\varepsilon T^{\kappa+\varepsilon}
                 \qquad(T\ge2).
\]
\end{theorem}

The theorem proves Conjecture~3.3 of Broderick, Fishman, and
Reich~\cite{BFR2011}. Their formulation uses the shells
\(3^j\le q\le3^{j+1}\). Restricting the cumulative bound gives the
shell bound, and geometric summation recovers the cumulative bound,
with the positive exponent slack rescaled by \(\kappa\).
Chow, Varj\'u, and Yu~\cite[Conjecture~1.1 and Theorem~1.2]{CVY2026}
formulated the analogous conjecture for missing-digit sets and
improved the packing bound for certain bases at least four.
Here we treat only the middle-third set. The counting conjecture grew out of
Mahler's question about rational approximation inside \(C\)~\cite{Mahler1984}.

Rahm et al.~\cite[Proposition~3.3]{RSTW2020} proved
\(N_C(T)\gg T^\kappa\log T\). Our
lower bound shows that no fixed power of the logarithm can close the gap.

\begin{theorem}\label{thm:lower}
For every fixed
\(\rho>0\) and all sufficiently large \(T\),
\[
 N_C(T)\gg_\rho T^\kappa\log T\,\exp\big((\log\log T)^\rho\big).
\]
The threshold may depend on \(\rho\). In particular, taking \(\rho=2\)
gives \(N_C(T)/(T^\kappa(\log T)^A)\to\infty\) for every fixed real \(A\).
\end{theorem}

A depth-\(d\) cylinder consists of those points of \(C\) with a
specified prefix of \(d\) allowed ternary digits. Let \(P(Y)\) count
the rational points of \(C\) whose reduced denominators are at most
\(Y\) and coprime to \(3\), including the endpoints when \(Y\ge1\).
For rescaled heights \(Y<2\) we use the same counting formula for
\(N_C(Y)\), with both counts zero for \(Y<1\).

\begin{theorem}\label{thm:lower-cylinders}
For an integer \(d\ge0\), let \(I\) be any depth-\(d\) cylinder, write \(Y=T/3^d\), and let \(v_3(q)\) denote the \(3\)-adic valuation of \(q\).
The number of \(a/q\in I\) of reduced denominator \(q\le T\) with
\(v_3(q)>d\) is exactly \(N_C(Y)-P(Y)\). For any fixed
\(\rho>0\) it is
\[
 \gg_\rho Y^\kappa\log Y\,\exp\big((\log\log Y)^\rho\big)
\]
for sufficiently large \(Y\), uniformly in the cylinder and its depth.
In particular, for every fixed \(0<\theta<1\), uniformly for
\(d\le\theta\lfloor\log_3 T\rfloor\) and all such cylinders, it is
\[
 \gg_{\rho,\theta} 2^{-d}T^\kappa\log T\,
             \exp\big((\log\log T)^\rho\big)
\]
for \(T\) sufficiently large depending on \(\rho,\theta\).
\end{theorem}

The two bounds give \(\log N_C(T)/\log T\to\kappa\). The growth of
\(N_C(T)/T^\kappa\) remains open. The same cancellation that obstructs
a direct upper bound drives the lower bound. We choose many primes
\(p\) for which \(p-1\) has only small prime factors. All these primes
divide \(3^n-1\) along a common progression of word lengths \(n\).
For even \(n\) we choose the primes to divide \(3^{n/2}-1\).
Complementing the digits of the second half of a word turns divisibility
of the numerator into a collision between two independent residues.
Cauchy--Schwarz bounds this probability from below even if the residues
are far from uniform. An exact count of prefixes converts the resulting
gain at selected lengths into a lower bound at every large height.

The full range of \(\rho\) uses the smooth shifted prime theorem
of OpenAI~\cite[Theorem~1.2]{WDG}. Lichtman's earlier
estimate~\cite[Theorem~1.1]{Lichtman2022} already gives the range
\(0<\rho<(32\sqrt e/15)\kappa\). Neither input enters the upper bound.

\subsection*{The local counting problem}

For the upper bound, first take \(x=a/q\in C\) with \(q>1\) prime to
\(3\). Under tripling modulo one, \(x\) has period
\(n=\operatorname{ord}_q(3)\), and every iterate stays in \(C\).
Starting at \(h=n\), we descend through divisors \(h\) of \(n\),
recording the signed displacement \(W_h=\{3^h x\}-x\), where braces
denote fractional part. Initially \(W_n=0\). The reduced denominator
of \(W_h\) is \(q/(q,3^h-1)\).

Suppose one step increases this denominator by a factor \(u\).
For a fixed preceding displacement and a fixed \(u\), the new
displacements modulo one lie on a single translate of the circle
grid of spacing \(1/u\). We must count both the possible factors
\(u\) and the occupied points on each grid. The product of the
successive factors and the remaining terminal factor is \(q\).

At a large step, group \(u\asymp U\) according to the size of a set
obtained from differences of occupied points by tripling and addition.
Write this size as \(U^\beta\). Up to small power losses, a Boolean
sumset inequality bounds the number of occupied points on each grid
by \(U^{\kappa\beta}\). To bound the number of grids, split \(u\)
into prime powers. On suitable components where every digit has
substantial conditional entropy, the projection of the enlarged set
has size close to that of the full product on a logarithmic scale. A common Fourier estimate on least common multiples
limits the number of such products for each fixed complementary factor.
The entropy deficit on the remaining components and restrictions on
their primes limit the number of complementary factors to
\(U^{(1-\beta)/2}\), again up to small losses. The factor \(1/2\)
comes from counting primes \(r\) of a given order \(d\) of \(3\).
They divide \(3^d-1\) and are \(1\bmod d\), which bounds the sum
of their inverse \(s\)-powers by \(O_s(d^{1-2s})\) for \(1/2<s<1\).
Section~\ref{sec:tariff} sums this over the allowed orders. Since \(\kappa>1/2\),
the two exponents satisfy
\[
                  \kappa\beta+\tfrac12(1-\beta)\le\kappa .
\]
Thus the bound applies to all choices at a given step together,
conditional on the displacements already observed.

Section~\ref{sec:itinerary} constructs the descent and accounts for the
short steps jointly. Sections~\ref{sec:detector} and~\ref{sec:native}
give the common detector, which works even when the independently chosen
grid fibers at a common lag have different offsets. The Boolean estimate
and its least-common-multiple application are in
Sections~\ref{sec:boolean}--\ref{sec:lcm}. Section~\ref{sec:tariff}
counts the complementary factors, and Section~\ref{sec:assembly}
assembles the upper bound and gives the exact identity for preperiods.
Section~\ref{sec:lower} uses that identity to prove the lower bound
and its cylinder refinement. Section~\ref{sec:metric} applies the
upper bound to intrinsic approximation. In particular the set of
points in \(C\) approximable by infinitely many distinct reduced
\(a/q\in C\) within \(q^{-\tau}\) has Hausdorff dimension
\(\kappa/\tau\) for \(\tau\ge1\). Daviaud~\cite[Theorem~1.1]{Daviaud2026v4}
obtained the dimension formula with a fixed bound on the number
of distinct prime factors of \(q\). Here all denominators are allowed.

We write \(G_u=u^{-1}\mathbb Z/\mathbb Z\) and use additive notation on
the circle. If \(A\) is a set and \(m\) a nonnegative integer, \(mA\)
denotes its \(m\)-fold sumset while \(m\cdot A=\{ma:a\in A\}\)
denotes its scalar image. All entropies and unmarked logarithms use
natural logarithms. Implied constants may depend on fixed tolerances,
but not on the height or the choices of affine offsets.
\section{A divisor itinerary and its small observations}\label{sec:itinerary}

Fix $0<\eta<1/4$, put $\xi=\eta^3$, and fix a threshold
$P_0\ge2$, independent of the height $T$.  We count nonendpoint
points $x=a/q\in C$ in lowest terms, with $(q,3)=1$ and
$T/2<q\le T$.  We can discard $q=1$.  Tripling modulo one permutes
the points of each such denominator: it shifts their periodic ternary
expansions, and its $n$th iterate is the identity, where
$n=\operatorname{ord}_q(3)$.  We use the following published consequence
of Bourgain's theorem: for every $\delta>0$, $n\ll_\delta q^\delta$
for represented $q$ coprime to $3$ \cite[\S6.2]{RSTW2020}. Thus
$n=T^{o(1)}$ uniformly here.  No bound of logarithmic order is needed.

For $h\mid n$ let
\[
 b(h)=(q,3^h-1),\qquad d(h)=q/b(h),\qquad
 W_h=\{3^h x\}-x.
\]
The last variable is a \emph{real} number in $(-1,1)$, whose class in
$\mathbb R/\mathbb Z$ has exact denominator $d(h)$ (the denominator
of zero is one). Initially $h=n$, $b(n)=q$ and $W_n=0$.
Write $m_{>P_0}$ for the factor of $m$ that remains on removing all
prime powers based at primes $\le P_0$.

We call $h$ the lag of the observation $W_h$. Decreasing the lag
along a chain of divisors can only increase $d(h)$ by an integer
factor. We choose the chain to control which prime powers can be
lost from $b(h)$ at a large increase. The relevant quantity for
each prime power is the part of its order supported on primes
above $P_0$.

\begin{lemma}[The denominator itinerary]\label{lem:itinerary}
There is a deterministic rule depending only on $q,T,\eta,P_0$ for
choosing a chain $n=h_0>\cdots>h_J=h_*$ of divisors, with
$h_*$ supported on primes $\le P_0$. The increments
$u_i=b(h_{i-1})/b(h_i)$ and terminal factor $b=b(h_*)$ satisfy
$b\prod_i u_i=q$. Each retained step is of one of two types:
\begin{enumerate}
\item A large step $h_{i-1}=ph_i$, where $p>P_0$ is prime and
$u_i>T^\eta$. Put $L=(h_{i-1})_{>P_0}$. Of the prime powers
$r^e\parallel b(h_{i-1})$ with
$(\operatorname{ord}_{r^e}3)_{>P_0}<L^\xi$, those not surviving
in full in $b(h_i)$ have product at most $T^\xi$.
\item A group of consecutive small steps, of combined increment at
most $T^{2\eta}$; its terminal and initial lags are both retained.
\end{enumerate}
There are $J\le 3/\eta+1$ steps.  The number of possible labels
consisting of $n$, the retained lags and types, and dyadic size
bins $(2^{j-1},2^j]$ for $j\ge0$ for all $u_i$ and $b$, is $T^{o(1)}$ with parameters fixed.
\end{lemma}
\begin{proof}
At lag $g$ with $L=g_{>P_0}>1$, choose a candidate $p\mid L$ at random
with probabilities $v_p(L)\log p/\log L$. A full component
$r^e\parallel b(g)$ of order $\ell=\operatorname{ord}_{r^e}3$ is not
entirely in $b(g/p)$ exactly if $\ell\nmid g/p$. As $\ell\mid g$, this
requires $v_p(\ell)=v_p(g)$. Its probability is at most
$\log(\ell_{>P_0})/\log L$. By linearity the expected sum of
$\log(r^e)$ over lost components with $\ell_{>P_0}<L^\xi$ is at most
$\xi\log b(g)\le\xi\log T$, even charging partially lost components
in full. Take a minimizer, breaking ties by the smallest $p$, and
repeat until $L=1$.

Keep each raw increment $>T^\eta$ unchanged. In each intervening
run, group consecutive increments until their product first reaches
$T^\eta$, then start again; keep a nonempty trailing group even if
its product is one. A completed group has product at most $T^{2\eta}$.
All increments and the terminal multiply to $q$, by cancellation.
There are at most $1/\eta$ large increments, at most $1/\eta$
completed groups, and at most $1+1/\eta$ trailing groups.
The retained lags are $\le n=T^{o(1)}$, and there are $O(\log(2T))$
bins per slot. All labels are functions of the denominator.
\end{proof}

\begin{lemma}[Fibres at fixed past]\label{lem:trace-fibres}
For a retained step $g\to h$, set $B=(3^g-1)/(3^h-1)$.
At fixed real $W_g$ and exact $u=b(g)/b(h)$, the torus values of
$W_h$ lie in a single translate of $G_u=(\tfrac1u\mathbb Z)/\mathbb Z$,
and $u\mid B$. Each such value has at most two real lifts.
At the terminal, fixing $W_{h_*}$ and $b$ puts $x$ in one translate
of $G_b$.
\end{lemma}
\begin{proof}
Modulo one, $B W_h=W_g$, and $d(h)/(B,d(h))=d(g)$. Thus
$(B,d(h))=u$; $d(g)$ is known from $W_g$, so $d(h)=ud(g)$ is
common to all the candidates. Multiplication by $B$ on $G_{d(h)}$
has kernel $G_u$. At the terminal $q=b\,d(h_*)$ is fixed and the
kernel of $3^{h_*}-1$ on $G_q$ is $G_b$.
\end{proof}

Counting each small step separately could cost order $\eta\log T$
per step, and there may be order $1/\eta$ such steps. Instead we
record when each of the first $O(\eta\log T+1)$ digit positions
first belongs to a nonconstant cycle. This allows us to bound the entropy of
all the small observations together.

\begin{lemma}[A joint entropy bound for the small observations]\label{lem:small-traces}
Fix a nonempty label of Lemma~\ref{lem:itinerary}, and let $X$ be
uniform on all its points. Write $W_i=W_{h_i}(X)$.
There is finite side information $E$ such that, in natural logarithms,
\[
 H(E)+\sum_{i\ {\rm small}} H(W_i\mid E,W_0,\ldots,W_{i-1})
 \ \le\ O\big(\eta\log(2/\eta)\big)\log T+O_\eta(1),
\]
uniformly over nonempty labels, with constants independent of $P_0$. No conditional distribution on a
real past is required to be invariant under tripling.
\end{lemma}
\begin{proof}
Write $X=\sum_{t\ge0}2w_t3^{-t-1}$ with $w_t\in\{0,1\}$ indexed
periodically modulo $n$. The ternary trits of
$Z_i=(1+W_i)/2$ are precisely $1+w_{t+h_i}-w_t$. Indeed their
series sums to $Z_i$ without any carry. These trits are unique:
$Z_i\in(0,1)$ has denominator prime to $3$, hence is not a triadic
endpoint.

For a small step let $U_i$ be the upper endpoint of its labeled bin, taken
$\le2T^{2\eta}$. Given $W_{i-1}$, the first
$M_i=\lceil 2\log_3 U_i\rceil+3$ trits specify $W_i$,
\emph{without} being given $u_i$. In fact the torus difference of
two candidates is killed by $B$ in Lemma~\ref{lem:trace-fibres}
and lies in $G_{\operatorname{lcm}(d,d')}$, where
$d,d'$ are their child denominators. Its order divides
\[
 (B,\operatorname{lcm}(d,d'))
 =\operatorname{lcm}((B,d),(B,d'))
 =\operatorname{lcm}(u,u')\le U_i^2.
\]
Distinct real $Z_i$ are thus separated by at least $1/(2U_i^2)$,
including when the torus values agree.

Let $M$ be the maximal such $M_i$ (zero if there are no small
steps). Say that $F_i(t)$ holds if the bits in the entire class
$t+h_i\mathbb Z$ modulo $n$ are constant.  The events decrease as
$i$ increases, and $F_0(t)$ always holds. For $0\le t<M$ record in
$E$ the bit $w_t$ and the first index $i$ at which $F_i(t)$ fails,
or a marker if it never fails. The indices include the large steps.
Then $H(E)\le M\log(2(J+1))$.

From $W_{i-1}$ one knows the differences
$w_{s+h_{i-1}}-w_s$ for every $s$. On each nonconstant
$h_{i-1}$-cycle they recover all the bits: a nonzero difference
fixes both endpoints, after which one integrates around the cycle.
At a site $t<M_i$ of a small observation, its trit is known if
$F_i(t)$ holds. It is also known if $F_{i-1}(t+h_i)$ fails, because
then the target bit is recovered and the source bit is recorded in $E$.
The remaining event
$F_{i-1}(t+h_i)\setminus F_i(t)$ is known given $E,W_{i-1}$:
the first event is read from the old difference cycle and the
second from the recorded index. On that event only the target bit
is unknown. The original uniform distribution is shift-invariant,
since its label depends only on $q$. With $\theta_i=\Pr(F_i(0))$,
the remaining event has probability $\theta_{i-1}-\theta_i$:
indeed $F_i(t)=F_i(t+h_i)\subseteq F_{i-1}(t+h_i)$.
Subadditivity of conditional entropy and the trit reconstruction
give the upper bound $M_i(\theta_{i-1}-\theta_i)\log 2$ for this
step. Across all small steps the sum is at most $M\log 2$, since
the omitted drops at large steps are nonnegative. Now
$M\le4\eta\log_3 T+O(1)$ and $J=O(1/\eta)$.
\end{proof}
\section{One detector for all grids at a given height}\label{sec:detector}

Put $e(x)=\exp(2\pi i x)$. We construct one
test, depending on a height bound $S$ but not on $q$, to be used on every
$G_q$ with $q\le S$. The test assigns a weight $D_S(q)$ to each
grid. The next section bounds mixed sumsets on that grid in terms
of this weight. When several grids are embedded in a common one,
we can then sum the weights over the possible least common multiples
of their moduli.

\begin{proposition}\label{prop:detector}
For all sufficiently large real $S$, put $t=\log S$ and
\[
 k=\left\lceil\frac{t}{\log\log t}\right\rceil,\quad
 L=\lceil t(\log t)^4\rceil,\quad
 d=\lceil\log_3(2k+1)\rceil,\qquad
 F_S(x)=\frac1L\sum_{j=1}^L e(3^{dj}x).
\]
Then $P_S=|F_S|^{2k}$ takes values in $[0,1]$, $k=o(\log S)$, and
the detector
\[
 D_S(q)=\sum_{z\in G_q}P_S(z)
 \quad\text{satisfies}\quad
 1\le D_S(q)\le q,\qquad \sum_{q\le S}D_S(q)\le S^{1+o(1)} .
\]
\end{proposition}
\begin{proof}
Expand $P_S(x)=\sum_m w_m e(mx)$. The $w_m$ form the probability
distribution of the difference of two independent sums of $k$ frequencies
drawn uniformly with replacement from $\{3^{dj}:1\le j\le L\}$.
The digits of each sum in base $3^d>k$ are its multiplicities. Thus a
collision requires the second tuple to be a permutation of the first, giving
$w_0\le k!/L^k\le (k/L)^k\le S^{-3}$ for large $S$.
Every other frequency satisfies
$\log(2+|m|)\ll dL+\log(2k)=(\log S)^{1+o(1)}$.

For any fixed $0<s<1$ and $m\ne0$, the number $b_S(m)$ of positive
divisors of $|m|$ at most $S$ satisfies
\[
 b_S(m)\le S^s \prod_{p\mid m}(1-p^{-s})^{-1}
 \le S^s\exp\bigl(O_s((\log(2+|m|))^{1-s})\bigr).
\]
Indeed there are at most $\log_2(2+|m|)$ distinct prime divisors,
the $i$th smallest is at least $i+1$, and
$-\log(1-p^{-s})\ll_s p^{-s}$. For each fixed $s$ the exponential factor
on our frequency range is $S^{o_s(1)}$, so $b_S(m)\le S^{o(1)}$
uniformly there, by taking $s$ arbitrarily small. No estimate for the
unrestricted divisor function at these frequencies is needed.
Orthogonality gives $D_S(q)=q\sum_{q\mid m}w_m$. The zero frequency
contributes at most $S^2w_0$ to the sum over $q$; each other $m$ is
charged at most $S b_S(m)$ before multiplication by $w_m$. This proves
the sum bound. The point $z=0$ contributes one and $P_S\le1$.
\end{proof}

\section{Signed sums of independent Cantor fibers}\label{sec:native}

We use $C$ also for the image of the middle-third Cantor set on the
circle. Multiplication by $3$ maps $C$ into itself. For $H=3^h$ with
$h\ge1$ write $[j]_H=1+H+\cdots+H^{j-1}$. If $Z$ is a circle set,
a centered fiber at modulus $q$ means any subset of
$(Z\cap (v+G_q))-v$, with $v$ any point of the circle. Thus independently
chosen fibers can always be added inside $G_q$.

\begin{theorem}\label{thm:native}
For every positive integer $m$ and $\sigma>0$ there are $p_0,S_0$
such that if $S\ge S_0$, $p>p_0$ is prime, $H=3^h$, and
$q\le S$ divides $[p]_H$, then for any $m$ independently chosen
centered fibers $A_i$ of $(H-1)\cdot C$ at $q$,
\begin{equation}\label{eq:native-mixed}
 \left|\sum_{i=1}^m(A_i-A_i)\right|\le S^\sigma D_S(q).
\end{equation}
For fibers of $C$ itself, the same conclusion holds for all $q\le S$,
without $p$, $H$, or any divisibility condition.
\end{theorem}

The first assertion requires the same $H$ for all factors in one sum,
but no relation between their offsets or their witnesses. In particular
further restrictions on each fiber are allowed. A sum of single signed
copies of such sets, with either sign on each, is up to translation a
subset of the sum in \eqref{eq:native-mixed}: fix one element in each
nonempty set and subtract it. The proof first controls the effective size of a convolution
after multiplying its inputs by bounded integers. We then remove
these multipliers. Finally we show that a convolution of nearly
maximal effective size gives a common cover for all the fibers.

\subsection*{A common frequency multiplier}
For a probability $\omega$ on a finite circle grid write
$\widehat\omega(a)=\sum_z \omega(z)e(az)$ and
$E(\omega)=(\sum_z\omega(z)^2)^{-1}$. We call $E(\omega)$ the effective size of $\omega$.
It is the reciprocal of the probability that two independent samples
coincide, and equals the support size for a uniform law.
Reflection is written
$\widetilde\omega$ and convolution is taken with counting measure.
We first allow an arbitrary fixed number $r$ of input laws $\pi_i$,
one per independently centered fiber, and set
$\lambda=\mathop{*}_{i=1}^r(\pi_i*\widetilde\pi_i)$.

Every probability on $C$ has a Fourier coefficient at some
$g\in\{1,\ldots,7\}$ of modulus at least $1/14$. Indeed the Fej\'er
kernel $\tfrac18|\sum_{a=0}^7e(a(x-1/2))|^2$ is at most
$1/(8\sin^2(\pi(x-1/2)))\le1/2$ on $C$. Its constant coefficient
is one and the absolute sum of its other coefficients is seven. Integrating
proves the assertion. It also applies to the distribution of $3^u X$
for any $C$-valued $X$ and integer $u\ge0$.

Write $v_i$ for the offset of fiber $i$. For each atom of $\pi_i$ fix a $C$-witness $X_i$ with
$(H-1)X_i-v_i$ equal to that atom modulo one, and choose the $X_i$
independently with the induced laws. Fix any sample time $u=d\ell$
($1\le\ell\le L$) from Proposition~\ref{prop:detector}. For each
$0\le n<M$ there are
$g_i(n)\in\{1,\ldots,7\}$ for which
\[
 \left|\prod_i \mathbb E e(g_i(n)3^u H^n X_i)\right|\ge a,
 \qquad a=14^{-r}.
\]
Pigeonhole the tuple and the angular octant of this product: on a set
$I$ of at least $M/(8\cdot7^r)$ times the tuple $(g_i)$ and octant
are fixed. Put $V_n=\prod_i e(g_i3^uH^n X_i)$ on the product probability
space. Independence and projection onto the central ray of the octant
give $|\mathbb E\sum_{n\in I}V_n|\ge a|I|/2$. Hence
\[
 \sum_{n,n'\in I}\operatorname{Re}\mathbb E(V_n\overline{V_{n'}})
 = \mathbb E\left|\sum_{n\in I}V_n\right|^2\ge a^2|I|^2/4.
\]
Take $M=M(r)$ large enough that $M/(8\cdot7^r)>8/a^2$. Removing
the diagonal, whose contribution is $|I|$, yields a pair $n>n'$
for which $|\mathbb E(V_n\overline{V_{n'}})|\ge a^2/8$. In other
words,
\begin{equation}\label{eq:native-mult}
 \prod_i |\widehat\pi_i(g_i3^u b)|\ge a^2/8,
 \qquad b=H^{n'}[n-n']_H .
\end{equation}
Here recentering contributes only constant phases. Crucially the
possibly large $b$ is the \emph{same} for every $i$. If $p>M$,
multiplication by $b$ permutes $G_q$: $H$ is prime to $[p]_H$, and
$\gcd([l]_H,[p]_H)=[\gcd(l,p)]_H=1$ for $1\le l<M$.
The identity follows by dividing
$\gcd(H^l-1,H^p-1)=H^{\gcd(l,p)}-1$ by $H-1$.
For fibers of $C$ itself one simply takes $b=1$ and applies the
seven-harmonic assertion to the genuine $3^u X_i$, before recentering;
no second moment or unit condition is needed in that case.

Pigeonhole over the $L$ sample times. One tuple $(g_i)$ and one pair
$(n,n')$ (no pair in the case of $C$) work at a fraction
$c_r>0$ of the times. Write $\mu_i=(g_i)_*\pi_i$ for pushforward
under scalar multiplication, $\nu=\mathop{*}_i
(\mu_i*\widetilde\mu_i)$ and $\nu_j=\nu^{*2^j}$ for $j\ge0$.
All Fourier coefficients of \(\nu\) and its convolution powers are nonnegative. By
\eqref{eq:native-mult}, or its $b=1$ version, for each fixed $j$
there is a constant $c_{r,j}>0$ such that
\[
 \sum_{z\in G_q} ((b)_*\nu_j)(z)F_S(z)\ge c_{r,j}.
\]
The expression on the left is real by symmetry. Jensen and
Cauchy--Schwarz give
\[
 c_{r,j}^{2k}\le \sum_z ((b)_*\nu_j)(z) P_S(z)
 \le \|\nu_j\|_2 D_S(q)^{1/2}
\]
since $P_S^2\le P_S$ and $b$ acts bijectively. Consequently
\begin{equation}\label{eq:native-scaled}
 E(\nu_j)\le D_S(q)S^{o_{r,j}(1)}.
\end{equation}
This error is uniform in the laws, $h,p,q$, and offsets once $p>M(r)$,
because $k=o(\log S)$.

\subsection*{Removing the bounded individual multipliers}
We use the weighted Balog--Szemer\'edi--Gowers lemma
\cite[Lemma~1]{TaoBSG}. In the counting-measure normalization used here,
if a symmetric probability $\rho$ on a finite abelian group satisfies
$\|\rho*\rho\|_2>K^{-1}\|\rho\|_2$, $K\ge2$, then there is a
symmetric set $B$ containing zero, with $B+B$ covered by $K^{O(1)}$
translates of $B$, $|B|\le K^{O(1)}E(\rho)$, and
$\rho(v+B)\ge K^{-O(1)}$ for some $v$. All such implied powers
are absolute. In particular $|s B|\le K^{O(s)}|B|$ for positive
integers $s$, by repeatedly using the covering.

Fix $\delta>0$, let $K=S^\delta$, and $J=\lceil2/\delta\rceil$.
The $\ell^2$ norms of probability laws on $G_q$ lie between $S^{-1/2}$ and one.
Therefore for some $0\le j<J$ we have
$\|\nu_{j+1}\|_2>K^{-1}\|\nu_j\|_2$. Apply the lemma with
$\rho=\nu_j$. By \eqref{eq:native-scaled},
$|B|\le K^{O(1)}D_S(q)S^{o_{r,\delta}(1)}$. Each $\mu_i$ is
a convolution factor of $\nu_j$, so averaging over the other factors
gives a translate $v_i'+B$ on which $\mu_i$ has mass $\ge K^{-O(1)}$.
Thus the restriction of $\pi_i$ to
$S_i=\{x:g_i x\in v_i'+B\}$ has at least this mass.

Put $b_0=\operatorname{lcm}(1,\ldots,7)$. On the event where the
two independent samples of each $\pi_i$ belong to $S_i$, their signed
sum, multiplied by $b_0$, belongs to $(2r b_0)B$. In fact the
translate cancels for each difference and $b_0/g_i$ is a positive
integer. Multiplication by $b_0$ has kernel of size at most $b_0$ on
$G_q$. An event of probability $\ge K^{-O(r)}$ for $\lambda$ is
therefore supported on at most $b_0K^{O(r b_0)}|B|$ points. By
Cauchy--Schwarz and $b_0$ absolute, this proves
\begin{equation}\label{eq:native-effective}
 E(\lambda)\le D_S(q) S^{O_r(\delta)+o_{r,\delta}(1)}.
\end{equation}
Neither concentration of the full supports nor a factorization of their
uniform sumset law has been inferred.

\subsection*{From effective size to full sumsets}
A bound on effective size alone allows many points of very small
mass. To control the whole support, we use the freedom to add
another fiber. If many translates of a concentrated part of a
near-maximizing law were disjoint, averaging over their centers
would increase the effective size beyond the available bound.

Fix $m,\sigma$ and put $\gamma=\min(1,\sigma)/(8m)$,
$R=\lceil 2/\gamma\rceil$. At fixed parameters $S,q$ and, in the
lagged case, $H,p$, let $M_r$ be the supremum of $E(\lambda)$
over all allowed $r$-tuples of laws. The origin gives singleton laws,
so $1\le M_r\le q\le S$. For some $1\le r\le R$ we have
$M_{r+1}\le S^\gamma M_r$, since otherwise $M_{R+1}>S$.
Choose laws giving $E(\lambda)\ge M_r/2$.

Fix a new $\delta>0$ small in terms of $m,R,\sigma$ and put
$J=\lceil 2/\delta\rceil$. As before, for some $0\le j<J$
the weighted lemma applies to $\lambda^{*2^j}$ with $K=S^\delta$.
This law is admissible for $M_{r2^j}$ by repeating the input laws.
By \eqref{eq:native-effective},
\[
             M_s\le D_S(q)S^{\sigma/4}\qquad(1\le s\le R2^J)
\]
for sufficiently large $S$ and, in the lagged case, sufficiently
large $p$. Indeed, after fixing this finite range, we apply
\eqref{eq:native-effective} with a separate tolerance for each $s$.
The symmetric set $B'$ supplied by the weighted lemma thus satisfies
\[
 |B'|\le D_S(q) S^{\sigma/4+O(\delta)},\qquad
 B'+B'\text{ covered by }S^{O(\delta)}\text{ translates of }B'.
\]
Restrict each $\pi_i$ to a translate of $B'$ carrying mass
$\ge S^{-O(\delta)}$, as before, and normalize to obtain $\pi_i'$.
Their signed convolution $\lambda'$ is supported on $G=(2r)B'$.
Since $\lambda'\le S^{O(r\delta)}\lambda$ pointwise,
$E(\lambda')\ge M_r S^{-O(r\delta)}/2$.

For each nonempty centered fiber $A$, choose a maximal $Y\subset A$
with the translates $y+G$ pairwise disjoint. If $u_Y$ is the uniform
law on $Y$, disjointness and the triangle inequality give
\[
 |Y|E(\lambda')=E(\lambda'*u_Y)
  \le E(\lambda'*u_Y*\widetilde u_Y)\le M_{r+1}.
\]
Thus $|Y|\le 2S^{\gamma+O(r\delta)}$, while maximality gives
$A\subset Y+(G-G)$. Apply this inclusion to all $m$ fibers with
the same $G$. After choosing the $2m$ centers in the signed sum,
the remainder belongs to $(8mr)B'$. Consequently
\[
 \left|\sum_{i=1}^m(A_i-A_i)\right|
 \le 2^{2m}D_S(q) S^{\sigma/4+2m\gamma+O_m(R\delta)}
 \le D_S(q)S^\sigma
\]
for $\delta$ sufficiently small and then $S$ sufficiently large.
This proves Theorem~\ref{thm:native}.
\section{Boolean growth at a fixed real displacement}\label{sec:boolean}

Fix a prime drop from lag \(ph\) to lag \(h\), and write \(H=3^h\),
\(M=[p]_H=1+H+\cdots+H^{p-1}\). We work with actual points
\(x\in C\cap(0,1)\) of reduced denominator \(q\) prime to \(3\);
the two integer endpoints can be counted separately. Fix the signed
\emph{real} number \(W=\{H^p x\}-x\), where braces denote fractional
part. Further restrictions on the possible witnesses are allowed.
Write \(d\) for the denominator of \(W\) (with denominator \(1\) for
zero). For each positive integer \(u\) let \(A_u\) consist of the distinct
circle values \(w=(H-1)x\bmod 1\) of exact denominator \(ud\).
In fact the denominator of each such \(w\) is a multiple of \(d\):
\(Mw=W\bmod 1\), so \(u=\gcd(M,ud)\). In particular \(u\mid M\);
two such values differ in the kernel of multiplication by \(M\) on
\(G_{ud}=(ud)^{-1}\mathbb Z/\mathbb Z\), which is \(G_u\). Thus
\(A_u\) is contained in one affine \(G_u\)-grid. The real child
\(\{Hx\}-x\in(-1,1)\) has at most two values above any given \(w\).

For example, take \(H=p=3\), \(W=0\) and \(u=13\).
The six nonconstant repeating words of length three give
\(x=a/13\) with \(a=1,3,4,9,10,12\). Their child values
\(2x\bmod 1\) have numerators \(2,5,6,7,8,11\) over \(13\).
Their differences already fill \(G_{13}\).

We want to apply the sumset inequality on the Boolean cube to
prefixes of the witnesses. Two issues arise. The prefixes must
distinguish the values of \(w\), and a single circle difference
\(w-w'\) must account for few distinct differences of prefix vectors.
We address the first by sampling along the orbit and the second by
varying just one real parameter.

\begin{proposition}[Growth of a conditional winding]\label{prop:bool-winding}
For every nonempty \(A_u\) as above,
\[
 |A_u|^{1/\kappa}
   \ll p^{3/2}u^{1/(p-1)}\,|A_u-A_u|,
 \qquad \kappa=\log 2/\log 3.
\]
The implied constant is absolute, independent of \(h\) and of the
restrictions on the witnesses.
\end{proposition}

\begin{proof}
Select one witness \(x=x(w)\) for each \(w\). Set
\[
 m=1+\Big\lceil \log_3(4\sqrt p)+\frac{\log_3 u}{p-1}\Big\rceil,
 \qquad x_j=\{H^j x\}\quad(0\le j\le p).
\]
The points \(x_j\) have their unique ternary expansions in the
digits \(0,2\): multiplication by \(H\) removes \(h\) digits, and
their reduced denominators remain prime to \(3\) and exceed one.
Form a Boolean vector \(F(w)\) by recording the first \(m\) ternary
digits, divided by \(2\), at each \(x_j\), \(0\le j<p\).

We first prove injectivity. Suppose \(F(w)=F(w')\), and use primes
on \(x_j\) for the second witness. Put \(v_j=x_j-x'_j\); the prefix
bound gives \(|v_j|\le 3^{-m}\) for \(j<p\). The equality
\(x_p-x_0=x'_p-x'_0=W\) gives \(v_p=v_0\) as real numbers.
Consequently \(t=(v_{j+1}-v_j)_{j=0}^{p-1}\) lies in the real
hyperplane \(E=\{y:\sum_j y_j=0\}\) and has Euclidean norm
\(\le 2\sqrt p\,3^{-m}\). Modulo \(\mathbb Z^p\), its coordinates
are \((H^j(w-w'))_{0\le j<p}\).

Consider the lattice
\[
 \Lambda=\{y\in E:y\bmod\mathbb Z^p
             =(H^j z)_{0\le j<p}\text{ for some }z\in G_u\}.
\]
It contains \(E\cap\mathbb Z^p\) with index at most \(u\), by the
first coordinate of the reduction map. The latter integer lattice
has covolume \(\sqrt p\) in \(E\) (use the basis \(e_j-e_{p-1}\),
\(0\le j<p-1\), whose Gram matrix is the identity plus the all-ones matrix and has determinant \(p\)). Thus \(\operatorname{covol}(\Lambda)\ge 1/u\).
Since \(u\mid M\), \(H^p z=z\) on \(G_u\); cyclic coordinate shift
preserves \(\Lambda\). If \(w\ne w'\), then \(t\ne0\) is a rational
vector in \(\Lambda\). The shift \(R\) on \(E\cap\mathbb Q^p\)
satisfies \(1+R+\cdots+R^{p-1}=0\). As
\(\Phi_p(X)=1+\cdots+X^{p-1}\) is irreducible over \(\mathbb Q\),
the minimal annihilating polynomial of this nonzero \(t\) is
\(\Phi_p\). Hence \(t,Rt,\ldots,R^{p-2}t\) span a full-rank
sublattice, of covolume at least \(1/u\). Hadamard's inequality
instead bounds their volume by \((2\sqrt p\,3^{-m})^{p-1}<1/u\).
This proves injectivity. Fixing the prior only modulo one would
not give the real equality \(v_p=v_0\) used here.

Next fix a single circle difference \(z=w-w'\). Put
\(e_j=(x_j-x'_j)/2\in(-1/2,1/2)\).
The integers removed when passing from \(H^j x\) to \(x_j\)
have only even ternary digits and are even; the same holds for
\(x'\). Thus \(e_j\equiv H^j e_0\pmod1\).
Writing \(a=(H-1)e_0\bmod1\), we have \(2a=z\), with at most two
choices of \(a\), and
\[
 e_j\equiv e_0+[j]_H a\pmod1,\qquad [0]_H=0.
\]
The ternary digits of \(1/2+e_j\) are one plus the successive
differences of the bits of \(x_j,x'_j\), by the series
\(1/2=\sum_{\ell\ge1}3^{-\ell}\). This number belongs to \((0,1)\)
and has denominator prime to \(3\), so it is not a ternary interval
endpoint. For a fixed \(a\), as the single parameter \(e_0\bmod1\)
varies, the vector of length-\(m\) prefixes of all \(1/2+e_j\) is
constant between at most \(p3^m\) endpoints: these are translates
of the \(3^m\) endpoints of the ternary partition, one partition for
each \(j\). No witness lies on them. The total number of differences
\(F(w)-F(w')\) over this \(z\) is therefore at most \(2p3^m\).

For \(E_1,E_2\subset\{0,1\}^s\) the integer-cube sumset inequality
of Woodall~\cite{Woodall1977} and Hajela and Seymour~\cite{HajelaSeymour1985},
in the form of~\cite[Corollary~1.11]{BIMP}, gives
\(|E_1+E_2|\ge (|E_1||E_2|)^{(\log_2 3)/2}\). Apply it to
\(F(A_u)\) and its translate-reflection \(\mathbf1-F(A_u)\). Then
\[
 |A_u|^{1/\kappa}\le |F(A_u)-F(A_u)|
     \le 2p3^m |A_u-A_u|.
\]
The definition of \(m\) gives the asserted coefficient.
\end{proof}

\paragraph{The terminal fiber.}
At the final lag \(h\), fix \(W=\{3^h x\}-x\) of denominator \(d\).
For a fixed \(u=\gcd(q,3^h-1)\), the relation
\((3^h-1)x=W\bmod1\) gives \(q=ud\). Its solutions in \(G_q\)
lie in one coset of \(G_u\). Now let \(A_u\) be the set of genuine
points \(x\) on this fiber, read modulo one. We have the stronger
bound
\begin{equation}\label{eq:bool-terminal}
 |A_u|^{1/\kappa}\le 2|A_u-A_u|.
\end{equation}
Indeed take \(m\) with \(3^{-m}<1/u\). Distinct points of one affine
\(G_u\)-grid cannot share their first \(m\) digits. For each fixed
circle difference there are at most two real differences \(x-x'\)
in \((-1,1)\); each specifies one Boolean prefix difference by the
ternary expansion of \(1/2+(x-x')/2\), as above. The same cube
inequality proves \eqref{eq:bool-terminal}.

\section{Stabilization and the quotient estimate}\label{sec:lcm}

Work at one fixed parent, either a drop or a terminal fiber as
above, with fixed common period \(n=\operatorname{ord}_q(3)\)
and one bin \(U/2<u\le U\). The reduced denominators \(q\le T\)
of different witnesses need not coincide. In both cases \(u\mid q\),
so \(\operatorname{ord}_u(3)\mid n\) (take the period to be \(1\)
if \(u=1\)); the represented-period estimate gives \(n=T^{o(1)}\)
uniformly. Discard empty \(A_u\). Define the symmetric, exactly
tripling-invariant set
\[
 S_u=\bigcup_{0\le t<\operatorname{ord}_u(3)}3^t\cdot(A_u-A_u)
       \subset G_u .
\]
It contains zero. No invariance of \(A_u\) is claimed. For every
\(\theta>0\) choose an integer \(a>1/\theta\). For some
\(j\in\{1,10,\ldots,10^{a-1}\}\) we have
\(|10jS_u|\le U^\theta |jS_u|\), because otherwise iteration would
give \(|10^a S_u|>U\). Put \(J=10^{a-1}\), call
\(\{1,10,\ldots,J\}\) the covering menu, and let \(B_u=4jS_u\) for
one such \(j\). The set \(2B_u=8jS_u\) is covered by at most
\(U^\theta\) translates of \(B_u\). Indeed, take a maximal family
of disjoint translates \(y+jS_u,\ y\in 8jS_u\); all lie in
\(9jS_u\subset10jS_u\). Each unchosen translate meets a chosen
one, so each \(y\) is in a chosen center plus \(2jS_u\subset B_u\).
The set \(B_u\) remains symmetric and exactly tripling-invariant,
and contains \(A_u-A_u\). We obtain, at a drop with \(p>P_0\),
\begin{equation}\label{eq:bool-container}
 |A_u|\ll T^{o(1)} U^{\kappa/(P_0-1)} |B_u|^\kappa ,
\end{equation}
using \(p\le n\); at the terminal the factor preceding
\(|B_u|^\kappa\) can be replaced by \(2^\kappa\).

Write \(u=KD\). Multiplication by \(K\) maps \(G_u\) onto \(G_D\).
For a given \(K\), the next estimate limits how often the image of
\(B_u\) can occupy a large fraction of \(G_D\). The proof takes a
high moment so that the cost of retaining \(K\) in the common grid
occurs only once per tuple.

\begin{lemma}[Quotient inventory at fixed complement]\label{lem:lcm}
Fix \(\theta,\sigma'>0\) and \(\eta>0\), and let
\(T^\eta\le U\le 2T\). For each integer \(1\le K\le U\), put
\(V=U/K\). At either kind of parent, for any subcollection of its
allowed indices,
\[
 \sum_{D:\,KD\ {\rm in\ the\ subcollection}} |K\cdot B_{KD}|
     \ll V U^{\sigma'} T^{o(1)} .
\]
For a drop the bound requires \(p>p_1(\theta,\sigma')\) for a
threshold \(p_1\) depending only on \(\theta\) and \(\sigma'\),
with no time-prime condition at the terminal. The implied constant
and the decay of \(T^{o(1)}\) may depend on
\(\theta,\sigma',\eta\), and the bound holds for sufficiently large
\(T\) uniformly in the parent, \(K\), the subcollection, and the
choices of \(j\) from the covering menu. No coprimality of \(K,D\)
is assumed.
\end{lemma}

\begin{proof}
Choose a fixed integer \(k>2/\sigma'\). For an ordered tuple of
admissible \(D_i\le V\), write
\[
 L=\operatorname{lcm}(D_1,\ldots,D_k),\qquad
 Q=K L=\operatorname{lcm}(KD_1,\ldots,KD_k).
\]
The identity follows prime by prime, including at primes dividing
\(K\). In the drop case \(Q\mid[p]_H\), for the \emph{same}
\(H,p\) throughout this tuple. Each constituent of
\(\sum_i B_{KD_i}\) can be expanded using the defining union of
rotations. For a choice of rotations the result is a sum of at
most \(4Jk\) sets of the form \(X-X\), where \(X=3^t\cdot A_{KD_i}\)
lies on one affine \(G_Q\)-grid. Indeed \(G_{KD_i}\subset G_Q\);
also \(3^t(H-1)x=(H-1)\{3^t x\}\bmod1\) with
\(\{3^t x\}\in C\). At the terminal \(X\) consists directly of
genuine shifted points \(\{3^t x\}\in C\). Thus all the difference
sets are of the kind tested by the common mixed-fiber estimate.
Their grid offsets may vary independently; the copies need not
share a realized prior. Since taking differences removes every
individual recentering, there is no cost for aligning offsets.

There are at most \(n^{4Jk}\) choices of the rotations. Let \(S\)
be a dyadic detector height with \(Q\le S\). For any fixed
\(\delta>0\), Theorem~\ref{thm:native},
at the finitely many orders up to \(4Jk\), gives
\begin{equation}\label{eq:lift-lcm}
 \left|\sum_{i=1}^k K\cdot B_{KD_i}\right|
 \le \left|\sum_{i=1}^k B_{KD_i}\right|
 \ll n^{4Jk} S^\delta D_S(Q).
\end{equation}
Here \(D_S(Q)\) is the common full-grid detector of
Proposition~\ref{prop:detector}, whose sum over
\(Q\le S\) is \(\le S^{1+o(1)}\). The first inequality is the
cardinality bound for the image under the \emph{single} scalar
\(K\); it uses no division by \(H-1\). At the terminal we use the
true-\(C\) assertion of the same theorem.

On the output side \(K\cdot B_{KD_i}\subset G_{D_i}\).
Addition from \(\prod_i G_{D_i}\) onto \(G_L\) is surjective:
its image is generated by the \(1/D_i\), and
\(\gcd_i(L/D_i)=1\). Each fiber has exactly \(\prod_i D_i/L\)
points. Restricting to the indicated subsets and applying
\eqref{eq:lift-lcm} gives
\[
 \prod_i |K\cdot B_{KD_i}|
       \ll \frac{V^k}{L}\,n^{4Jk} S^\delta D_S(KL).
\]
There are at most \(\tau(L)^k=T^{o(1)}\) ordered tuples for each
\(L\), by the divisor bound since \(L\le V^k\le(2T)^k\).
Group by \(W\le L<2W\) for dyadic \(W\ge1\), taking a \emph{single}
dyadic \(S\) with \(2KW\le S<4KW\) for that shell. Nonempty shells
have \(S\ge Q>U/2\); also \(S\le 4 K V^k\le 4U^k\). Since \(KL\)
is different for each \(L\), the complete detector budget, even
though it includes many unused moduli, gives
\[
 \sum_{W\le L<2W}D_S(KL)\le S^{1+o(1)}.
\]
After expansion of the \(k\)-th power of the desired sum, the shell
therefore contributes at most
\[
 V^k T^{o(1)}\,\frac{S^{1+\delta}}{W}
   \ll_{k,\delta} V^k K U^{k\delta} T^{o(1)} .
\]
The subpower factor includes \(n^{4Jk}\) and the uniform detector
budget error. There are \(O_k(\log(2T))\) shells. Taking a \(k\)-th
root costs \(K^{1/k}\le U^{1/k}\), not a factor \(K\) in each
coordinate. Choose \(\delta<\sigma'/2\), then \(p_1\) sufficiently
large for the fixed mixed orders and this tolerance, and finally
\(T\) large enough that \(T^\eta/2\) exceeds the height threshold
of Theorem~\ref{thm:native} (since \(S>U/2\ge T^\eta/2\)). This
proves the lemma, including \(K=1\) and
\(D_i=1\). The next section counts the possible
complements \(K\).
\end{proof}
\section{Polarization and the cost of a complementary modulus}\label{sec:tariff}

Fix the preceding real observations and the original arithmetic
itinerary. We count the possible moduli $u$ in a bin $U/2<u\le U$.
We will choose the factorization $u=KD$ separately for each $u$,
using the uniform distribution on $B_u$. Here $B_u=4jS_u$ is the enlarged
set constructed in Section~\ref{sec:lcm}. In particular $B_u\subset
G_u$ is nonempty, exactly invariant under multiplication by $3$, and
$B_u+B_u$ is covered by at most $U^\theta$ translates of $B_u$.
The argument also applies at the terminal node, with $u$ the residual
modulus.

The aim is to put in $D$ whole prime powers on which $B_u$ has
a large joint projection, so that Lemma~\ref{lem:lcm} applies for
each fixed $K$. The next lemma explains how to find them. Adding
independently rotated copies raises the conditional entropy of
each qualifying digit to nearly its maximum. Since
the sumset grows little, the total entropy gain must be small.

\begin{lemma}[Polarization in prime digits]\label{lem:digits}
Fix $0<c,\delta,\rho<1$. There exist integers $m,R$, depending only on
these parameters, with the following property. Let $3\nmid u$, let
$\varnothing\ne B\subset G_u$ be invariant under multiplication by $3$,
and suppose $B+B$ is covered by $M$ translates of $B$. Use the Chinese
remainder isomorphism from $G_u\simeq\mathbb Z/u\mathbb Z$ to its
prime-power coordinates. In any fixed order of their base-prime digits
that places lower digits before higher digits in each coordinate, let
$h_i$ be the entropy of digit $i$ of a uniform $X\in B$, conditional on
all preceding digits. Denote its base by $r_i$. For any selection $I$
of digits satisfying
\[
 r_i>R,\qquad \operatorname{ord}_{r_i}(3)\ge r_i^c,
 \qquad h_i\ge\delta\log r_i ,
\]
one has
\[
 \sum_{i\in I}(\log r_i-h_i)
 \le \rho\sum_{i\in I}\log r_i+(m-1)\log M .
\]
\end{lemma}

\begin{proof}
Take $m$ independent copies $X_1,\ldots,X_m$ of $X$, and, independently,
choose $t_1,\ldots,t_m$ uniformly and independently modulo
$\operatorname{ord}_u(3)$, using least nonnegative representatives.
The case $u=1$ is empty. Put $Y=\sum_l3^{t_l}X_l$, and let
$e_i=H(Y_i\mid Y_{<i},\boldsymbol t)$. In bounding $e_i$ below we may
instead condition on $\boldsymbol t$ and the $m$ individual input
histories $X_{l,<i}$: these determine every preceding output digit.
Indeed, for a digit at level $j$ (the units digit is level $0$) of
an $r$-primary coordinate, let $b_l$ be its known residue modulo $r^j$
in $[0,r^j)$, and $v_l$ its current digit. The output digit is
\[
 \left\lfloor r^{-j}\sum_l3^{t_l}b_l\right\rfloor+
 \sum_l(3^{t_l}\bmod r)v_l \pmod r .
\]
The first term is known. The remaining terms are independent conditional
on the individual histories and the times. Adding independent variables
on a finite group cannot lower the entropy of any one summand
(condition on the other summands). Thus $e_i\ge h_i$ for every $i$.

We claim also $e_i\ge(1-\rho)\log r$ whenever the hypotheses for $I$
hold. Write $\mu_z$ for the conditional digit law given a single history
$z$, and $a_z$ for its mass on atoms of size at most $r^{-\delta/4}$.
Separating these atoms from their complement gives
\[
 H(\mu_z)\le\log 2+(\delta/4)\log r+a_z\log r
\]
since the complement has at most $r^{\delta/4}$ elements.
Hence $\mathbb E a_z\ge\delta/2$ for large $r$. Flag a copy if its
current atom is in that small-atom set and $a_z\ge r^{-\delta/8}$.
The probability of a flag is at least $\delta/3$, and conditional on
its history and positive flag a copy has maximum atom at most
$r^{-\delta/8}$. The flags of the copies are independent and do not
depend on the times. We may lower bound the output entropy by
additionally conditioning on all these flags.

We use the prime-field subgroup exponential-sum estimate of
Bourgain, Glibichuk and Konyagin \cite[Theorem~6]{BGK}: for some $b=b(c)>0$ and
$C=C(c)$, if $\Gamma\subset\mathbb F_r^\times$ is a subgroup of size
at least $r^c$, the absolute value of the average of any nontrivial
additive character over $\Gamma$ is at most $C r^{-b}$.
For a flagged conditional law $\nu$ and $v\ne0$, expand the squared
Fourier coefficient with two independent samples from $\nu$.
The diagonal has mass at most $r^{-\delta/8}$; off the diagonal
$3^{t_l}\bmod r$ is uniform on $\langle3\rangle$, so
\[
 \mathbb E_{t_l}|\widehat\nu(3^{t_l}v)|^2
 \le r^{-\delta/8}+Cr^{-b}\le r^{-b'}
\]
for some $b'>0$ and large $r$. Fix $J$ with $Jb'\ge2$.
Conditional on histories and flags with at least $J$ positive flags,
independence of the times and Parseval give mean conditional collision
probability for the output digit at most
$r^{-1}(1+(r-1)r^{-Jb'})$. The known shift can depend on all the times
without changing this probability; the remaining, possibly unflagged,
Fourier factors have modulus at most one. Entropy is at least minus the
logarithm of collision probability, so Jensen gives mean conditional
entropy at least $\log r-\log(1+r^{-1})$ in this case. Choose $m$ so that
the probability of fewer than $J$ successes in $m$ Bernoulli trials of
parameter $\delta/3$ is at most $\rho/2$, then take $R$ sufficiently
large. This proves the claim. Only independence \emph{between copies}
has been used; the clocks of different primes in one copy may coincide.

Finally $Y$ belongs to the $m$-fold sumset of $B$. Iterating the
translate cover shows that this sumset has at most $M^{m-1}|B|$
elements. Consequently
\[
 0\le\sum_i(e_i-h_i)=H(Y\mid\boldsymbol t)-\log|B|
 \le (m-1)\log M .
\]
Applying the two lower bounds for $e_i$ proves the lemma.
\end{proof}

\begin{lemma}[Prime-base catalogue]\label{lem:basecatalog}
Fix $P_0\ge2$, $\xi>0$, and $1/2<s<1$. Recall that $d_{>P_0}$ denotes
the factor of $d$ composed of prime powers at primes exceeding $P_0$.
Consider either all primes $r\ne3$ with $d=\operatorname{ord}_r(3)$
satisfying $d_{>P_0}=1$, or, for one fixed $L>1$ supported on primes
exceeding $P_0$, all those with $d_{>P_0}\mid L$ and
$d_{>P_0}\ge L^\xi$. In either catalogue the number of squarefree
products of the allowed bases not exceeding $V\ge1$ is
$O_{s,\xi,P_0}(V^s)$, uniformly in $L$.
\end{lemma}
\begin{proof}
At a fixed order $d$ there are $O(d)$ possible primes since their
product divides $3^d-1$. Each is $1\bmod d$. The $j$th smallest is
at least $1+jd$, whence
\[
 \sum_{\operatorname{ord}_r(3)=d}r^{-s}
 \ll_s d^{-s}\sum_{j\ll d}j^{-s}\ll_s d^{1-2s}.
\]
Write $a=2s-1>0$. The sum of $w^{-a}$ over integers with all prime
factors $\le P_0$ is $\prod_{p\le P_0}(1-p^{-a})^{-1}$, with the
product taken over primes. In the second case this constant is
multiplied by at most $\tau(L)L^{-a\xi}=O_{a,\xi}(1)$, by the divisor
bound. Thus $\sum_r r^{-s}$ is uniformly bounded and so is
$\prod_r(1+r^{-s})$. Multiplying the latter by $V^s$ gives the count.
\end{proof}

\begin{proposition}[Adaptive complementary count]\label{prop:tariff}
Fix a large-drop node or a terminal node, its original arithmetic
labels (in particular $n=\operatorname{ord}_q(3)=T^{o(1)}$), and
its actual preceding observations. Take $T^\eta\le U\le 2T$ with
fixed $\eta>0$. For every $\sigma>0$, with the covering exponent
$\theta$ sufficiently small and the tolerance $\lambda$ in Lemma~\ref{lem:lcm}
sufficiently small, the number of eligible moduli $U/2<u\le U$ with
$|B_u|\ge U^\beta$ satisfies, uniformly for $0\le\beta\le1$,
\[
 \#\{u\}\ \ll\ T^{\xi+o(1)}U^{(1-\beta)/2+\sigma}.
\]
At a terminal node the factor $T^\xi$ is omitted. For large drops take
$P_0\ge p_1(\theta,\lambda)$ after choosing the two tolerances. The estimate holds for sufficiently large $T$ depending on
$\eta,\sigma,\theta,\lambda,P_0$. Both the implied constant and
the decay of the $o(1)$ term are uniform over the labels, nodes,
bins and preceding observations.
\end{proposition}

\begin{proof}
We first record the arithmetic information from
Lemma~\ref{lem:itinerary} at a single node. At a prime drop the part
of the entering lag supported on primes $>P_0$ is $L$. Outside primes
dividing $n$, the low-order part lost has product at most $T^\xi$ by
the itinerary choice, and all other lost bases lie in the second
catalogue of Lemma~\ref{lem:basecatalog}. At the terminal all orders
divide the terminal lag, so the first catalogue applies. These are
statements about the original itinerary. Indeed, if $r^e\mid q$ and
$r\nmid 3n$, the order at $r^e$ equals the order at $r$, because their
quotient is an $r$-power and divides $n$. Such a component leaves the
lag gcd in its entirety or not at all. Partial losses over $r\mid n$
need not satisfy this assertion.

Choose a large integer $A$, small $c,\delta,\rho>0$ and
$1/2<s<1$ close to $1/2$. Let $m,R$ be as in Lemma~\ref{lem:digits}.
Put aside, in the following order, the parts of $u$ listed here.
Their products, taken separately, have the indicated number of
possible values. The products themselves can be large.
\begin{enumerate}
\item The part on primes dividing $n$ or at most $R$: $T^{o(1)}$ choices.
For each fixed $v>0$ the number is at most
$U^v\prod_{r\mid n\ \mathrm{or}\ r\le R}(1-r^{-v})^{-1}$.
The logarithm of the product is $O_{v,R}(1+\log(2n))=o(\log T)$.
Taking arbitrarily small fixed $v$ gives the assertion.
\item The remaining low-order loss of the itinerary: at most $T^\xi$
choices by its height, and no such part is needed at the terminal.
\item All remaining full powers $r^e$ with $e\ge A$: $O_A(U^{2/A})$
choices, since
$\prod_r(1+\sum_{e\ge A}r^{-2e/A})<\infty$.
\item All remaining bases with $\operatorname{ord}_r(3)<r^c$,
including their powers: $O_c(U^{3c})$ choices. Indeed, at most
$O(Y^{2c})$ such bases lie below $Y$, by summing $O(d)$ over
$d\le Y^c$. Dyadic summation gives $\sum_r r^{-3c}<\infty$
over these bases, so the full geometric Euler product converges.
\end{enumerate}
For the rest, call a full block $r^e$ active if \emph{every} digit
has $h_i\ge\delta\log r$ for $X$ uniform on $B_u$, using a fixed
order for that $u$. Put the product of these whole blocks in $D$, and
put $K=u/D$. Empty products are allowed. The complementary factor
$K$ includes all parts put aside. Lemma~\ref{lem:digits} and
$M\le U^\theta$ imply that the sum of the entropy deficits of the
active digits is at most
$\alpha\log U$, where $\alpha=\rho+(m-1)\theta$.
Conditioning only on previous active digits instead of on the full
histories can only increase the corresponding entropies. The
projection of $B_u$ on its active blocks therefore has at least
$D U^{-\alpha}$ elements. Since $(D,K)=1$, multiplication by $K$
kills exactly the complement and is invertible on the active blocks.
In particular
\[
                 |K\cdot B_u|\ge D U^{-\alpha}.
\]
For each \emph{fixed} integer $K$, use Lemma~\ref{lem:lcm} with
tolerance $\lambda>0$: its sum of $|K\cdot B_{KD}|$ over eligible
$D$ is $\ll (U/K)U^\lambda T^{o(1)}$. Since $D\ge U/(2K)$, there
are at most $O(U^{\alpha+\lambda}T^{o(1)})$ choices of $D$ in
our selection, including when $K=1$ or $D=1$.

It remains to count $K$, which depends on the set $B_u$. Every
remaining inactive block has a digit with deficit at least
$(1-\delta)\log r$. Since all deficits are nonnegative and sum
to $\log u-\log|B_u|$, the product of these distinct bases satisfies
\[
    \sum_{r\ {\rm remaining\ inactive}}\log r
           \le \frac{(1-\beta)\log U}{1-\delta}.
\]
For $1\le e<A$ put $V_e$ equal to the least power of two not below
the product of these bases of exponent $e$ (use $1$ for an empty
product). There are $O_A((1+\log U)^A)$ vectors of bins. In any
nonempty vector,
$\sum_e\log V_e\le A\log2+(1-\beta)\log U/(1-\delta)$.
For each $e$ the eligible base products are squarefree subproducts
of the \emph{original} node catalogue, so at most
$O_{s,\xi,P_0}(V_e^s)$ can occur. Raising a chosen product to the
known exponent $e$ recovers that part of $K$. This counting argument
uses neither a newly valid itinerary after deletion nor independence
among the factors; the bins are a device for a union bound at this
parent, not extra labels on the stationary point distribution.

Multiplication of the counts for the parts put aside, the remaining
inactive choices, and the choices at fixed $K$ gives the asserted
estimate with exponent on $U$ at most
\[
 \frac{s(1-\beta)}{1-\delta}
       +\frac2A+3c+\rho+(m-1)\theta+\lambda ,
\]
besides $T^{o(1)}$ and the possible $T^\xi$. First choose
$A,c,\delta,\rho,s$ to make the excess over $(1-\beta)/2$
small uniformly in $\beta$; next fix $m,R$, then $\theta$ and
$\lambda$. The large time-prime cutoff needed to realize the
cover and Lemma~\ref{lem:lcm} can be taken afterwards.
\end{proof}
\section{Assembly of the count}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first count the nonendpoint points with denominator coprime to \(3\)
in one shell \(T/2<q\le T\). Fix the parameters of
Lemma~\ref{lem:itinerary} and one nonempty label class. Choose \(X\)
uniform from it. Let \(E\) and the real traces \(W_i\) be as in
Lemma~\ref{lem:small-traces}. Since the data \((E,W_1,\ldots,W_J,X)\)
include \(X\) and are functions of \(X\), the logarithm of the size of the
label class is
\[
 H(E)+\sum_{i=1}^J H(W_i\mid E,W_1,\ldots,W_{i-1})
       +H(X\mid E,W_1,\ldots,W_J).
\]
The side information and the small steps together cost
\(O(\eta\log(2/\eta))\log T+O_\eta(1)\). We now bound the other
conditional entropies uniformly in the conditioning values that occur.

At a large step, use its dyadic upper bin endpoint \(U\). For each
\(u\) in the bin, the entire possible child trace lies above the set
\(A_u\) of Section~\ref{sec:boolean} with at most two lifts per point.
In this application use all eligible witnesses with the fixed past
and label; any further restrictions can only decrease the counts.
Discard empty fibers and put the nonempty ones into intervals of
width at most \(\Delta>0\) according to
\(\log |B_u|/\log U\). If the lower end of such an interval is \(\beta\),
then Proposition~\ref{prop:tariff} bounds the number of moduli by
\(T^{\xi+o(1)}U^{(1-\beta)/2+\sigma}\). By
\eqref{eq:bool-container}, each contributes at most
\(T^{o(1)}U^{\kappa(\beta+\Delta)+\kappa/(P_0-1)}\) points. Since
\(\kappa>1/2\), their total over all intervals, including the lifts, is
\[
 \ll_{\Delta} T^{\xi+o(1)}
      U^{\kappa+\sigma+\kappa\Delta+\kappa/(P_0-1)} .
\]
At the terminal step, for \(U\ge T^\eta\) use the same argument with
the bound \eqref{eq:bool-terminal}, and omit \(T^\xi\) and the
\(P_0\)-dependent power of \(U\). If the terminal upper bin endpoint
is less than \(T^\eta\), there are at most \(O(U^2)\) possibilities:
there are at most \(U\) moduli and at most \(U\) points per affine
grid. Each conditional entropy is at most the logarithm of the
corresponding support bound.

There are \(O(1/\eta)\) steps. The product of the true large increments
and the terminal modulus is at most \(q\), so the sum of the logarithms
of the corresponding bin upper endpoints is at most
\(\log T+O(1/\eta)\). The total extra loss outside the powers of the bin
endpoints is at most
\(O(\eta\log(2/\eta)+\eta+\xi/\eta)\log T+o(\log T)\), at fixed
parameters. After division by \(\log T\) the total cost is therefore
at most
\[
 \kappa+\sigma+\kappa\Delta+\frac{\kappa}{P_0-1}
 +O\big(\eta\log(2/\eta)+\eta+\xi/\eta\big)+o(1).
\]
To obtain any prescribed positive slack, first choose
\(\eta\) small and set \(\xi=\eta^3\). Then choose \(\sigma\) and
\(\Delta\) small. Follow the choice of parameters in the proof of
Proposition~\ref{prop:tariff}: fix the digit-entropy tolerances and
number of copies before the covering exponent; next use a fixed
finite covering menu and a fixed moment order for
Lemma~\ref{lem:lcm}. Finally choose \(P_0\) large enough for the
resulting finite number of inputs in Theorem~\ref{thm:native}, as well
as for the loss \(\kappa/(P_0-1)\). Only after these choices let \(T\)
grow. The stationary label count and the rotation losses are then
\(T^{o(1)}\); no claim of stationarity under conditioning is used.
This proves the bound with arbitrary positive slack for one shell.
Geometric summation gives the same bound for all purely periodic
points up to height \(T\), including the two endpoints at \(q=1\).

For a general reduced denominator \(q=3^j d\), with \(3\nmid d\),
deleting the first \(j\) ternary digits gives a point of reduced
denominator \(d\) and leaves at most \(2^j\) possible prefixes.
The integer tails \(0,1\) obey the same upper count. If the pure count
is \(O_\varepsilon(Y^{\kappa+\varepsilon})\) at height \(Y\ge1\),
the full count is bounded by a constant times
\[
 \sum_{0\le j\le\log_3 T} 2^j
                  (T/3^j)^{\kappa+\varepsilon}
 \le T^{\kappa+\varepsilon}\sum_{j\ge0}3^{-j\varepsilon}.
\]
This proves the theorem.
\end{proof}

For the lower bound we need the exact number of prefixes that
preserve all \(j\) factors of \(3\) in the denominator. If \(P(Y)\)
counts the points up to reduced height \(Y\) with \(3\nmid q\), then
\begin{equation}\label{eq:preperiod}
 N_C(T)=P(T)+\sum_{j=1}^{\lfloor\log_3 T\rfloor}2^{j-1}P(T/3^j).
\end{equation}
In fact, write a pure tail as \(a/d=0.\overline B_3\), with
\(b\in\{0,2\}\) the last trit of \(B\). This includes the constant
tails \(0,1\). One has \(a/d\equiv-b\pmod3\), by using the displayed
periodic denominator \(3^{|B|}-1\). Attach a prefix of length \(j\)
and integer value \(A\). The new numerator \(dA+a\) is coprime
to \(d\), and it is prime to \(3\) exactly when the last trit of
\(A\) differs from \(b\). Exactly half the prefixes thus give reduced
denominator \(3^j d\), and every point of this exact \(3\)-adic
valuation is recovered by stripping \(j\) trits.

For example, the tail \(0.\overline{02}_3=1/4\) ends its period
in \(2\). Prefixing \(0\) gives \(1/12\), whereas prefixing \(2\)
gives \(3/4\), losing the factor of \(3\).

At \(T=3^m\), put \(F_m=2^{-m}P(3^m)\). Then
\begin{equation}\label{eq:normalized-preperiod}
  2^{-m}N_C(3^m)=F_m+\tfrac12\sum_{0\le k<m}F_k.
\end{equation}
In particular, bounded averages of the nonnegative \(F_m\) would be
equivalent to an upper bound \(N_C(T)\ll T^\kappa\log(2T)\).
The lower bound in Section~\ref{sec:lower} shows instead that these
averages tend to infinity.
\section{Counting simultaneous cancellations}\label{sec:lower}

The lower bound is independent of Theorem~\ref{thm:main}. It uses
the gain from cancelling a divisor of \(3^n-1\) in a repeating word.
We first sum this gain over the reduced height ranges reached by words
of the same length. We then arrange for many primes to divide \(3^n-1\)
at the same lengths \(n\).

\begin{lemma}\label{lem:cancellation}
Let \(n\) be a positive even integer and \(Q\) a positive odd squarefree
divisor of \(3^{n/2}-1\). With \(J=\lfloor\log_3 Q\rfloor\) and
\(F_m=2^{-m}P(3^m)\) as in \eqref{eq:normalized-preperiod}, we have
\[
 \sum_{j=0}^J F_{n-j}\ \ge\
 \frac12\prod_{p\mid Q}\left(1+\frac{p^\kappa-1}{p}\right),
\]
where the product runs over primes.
\end{lemma}

\begin{proof}
Let \(X=\sum_{i=0}^{n-1}b_i3^i\) for independent uniform bits \(b_i\in\{0,1\}\).
The \(2^n\) repeating words give distinct fractions \(2X/(3^n-1)\),
even if some have shorter least period. Put \(D=\gcd(X,Q)\).
For \(j=\lfloor\log_3 D\rfloor\), the reduced denominator is
prime to \(3\) and at most \((3^n-1)/D<3^{n-j}\).
Counting each word only in its assigned term gives
\[
 \sum_{j=0}^J F_{n-j}\ge
 \mathbb E\,2^{\lfloor\log_3 D\rfloor}\ge\tfrac12\mathbb E D^\kappa .
\]

For each positive divisor \(d\mid Q\), write \(X=Z+3^{n/2}Z'\), where
\(Z,Z'\) are independent copies of the half-word. Modulo \(d\),
we have \(X\equiv Z+Z'\). Complementing every bit preserves the law of the second half-word and sends \(Z'\)
to \((3^{n/2}-1)/2-Z'\), which is congruent to \(-Z'\) since
\(d\) is odd. Thus Cauchy--Schwarz gives
\[
 \Pr(d\mid X)=\Pr(Z\equiv Z'\pmod d)
 =\sum_{r\bmod d}\Pr(Z\equiv r\pmod d)^2\ge\frac1d.
\]
Now expand
\[
 D^\kappa=\prod_{p\mid Q}
       \bigl(1+(p^\kappa-1)\mathbf 1_{p\mid X}\bigr).
\]
Every coefficient is nonnegative. Applying the bound \(1/d\) to
each joint divisibility event gives the claimed product, without
assuming independence across primes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Fix \(\rho>0\). Choose constants \(0<\delta<\kappa\) and
\(0<\beta<1/4\) so that
\[
                 \kappa-\delta>\beta\max(1,\rho).
\]
By the smooth shifted prime theorem of OpenAI~\cite[Theorem~1.2,
(1.1)]{WDG}, for all sufficiently large integers \(x\) there are
at least \(x^{1-\delta}\) primes in \((2x,5x]\) for which every
prime factor of \(p-1\) is at most \(x^\beta\). The threshold
may depend on both parameters. We need no uniformity as
\(\beta\) tends to zero.

Let \(Q\) be the product of these primes and put
\[
 R=2x^2\prod_{\substack{r\le x^\beta\\ r\ {\rm prime}}}
                 r^{\lfloor\log(5x)/\log r\rfloor}.
\]
For large \(x\) every selected prime exceeds \(3\). Each \(p-1\) divides \(R/2\), so Fermat's little theorem
gives \(Q\mid 3^{n/2}-1\) for every positive multiple \(n\) of \(R\).
Also
\[
 J=\lfloor\log_3 Q\rfloor=O(x\log x)<R,\qquad
 \log R\ll_\beta x^\beta,
\]
using the Chebyshev bound \(\pi(y)\ll y/\log y\) for the number of primes
up to \(y\). Each prime in Lemma~\ref{lem:cancellation} contributes
at least a constant times \(x^{\kappa-1}\) to the logarithm of the
product. Hence
\[
 \sum_{j=0}^J F_{n-j}\ge\tfrac12\exp(c x^{\kappa-\delta})
\]
for some absolute \(c>0\).

For \(M\ge4R\) there are at least \(M/(2R)\) positive multiples
\(n<M\) of \(R\). Their intervals \([n-J,n]\) are disjoint, so
\[
 \frac1M\sum_{m=0}^{M-1}F_m
 \ge \frac{\exp(c x^{\kappa-\delta})}{4R}
 \ge \exp\bigl((c/2)x^{\kappa-\delta}\bigr)
\]
for large \(x\), since \(\beta<\kappa-\delta\).
For every sufficiently large \(M\), take
\(x=\lfloor a(\log M)^{1/\beta}\rfloor\) with \(a=a(\rho)>0\) small
enough that \(R\le M^{1/2}\). By \eqref{eq:normalized-preperiod},
\[
 N_C(3^M)-P(3^M)
 \ge 2^{M-1}M\exp\bigl(c'(\log M)^{(\kappa-\delta)/\beta}\bigr)
\]
for some \(c'=c'(\rho)>0\). This counts points with denominator divisible
by \(3\), hence is nondecreasing in the height. Taking
\(M=\lfloor\log_3 T\rfloor\) and using
\((\kappa-\delta)/\beta>\rho\) gives
\begin{equation}\label{eq:positive}
 N_C(T)-P(T)\gg_\rho T^\kappa\log T\,
                      \exp\bigl((\log\log T)^\rho\bigr).
\end{equation}
This proves the theorem.
\end{proof}

\begin{remark}
The range \(0<\rho<(32\sqrt e/15)\kappa\) also follows using only
Lichtman's shifted-prime estimate~\cite[Theorem~1.1]{Lichtman2022}
in place of~\cite{WDG}. The restriction \(\beta<1/4\) was
specific to that input. Instead choose
\(15/(32\sqrt e)<\beta<\kappa/\max(1,\rho)\) and then \(\delta>0\)
small enough as above. Lichtman's interval is \((x,2x]\) and
the lower bound \(x/(\log x)^{O_\beta(1)}\) up to a constant
still exceeds \(x^{1-\delta}\) for large \(x\).
The same \(R\) and all subsequent estimates work unchanged.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:lower-cylinders}]
Write \(A\) for the integer of the specified prefix. The cylinder map
is \(y\mapsto (A+y)/3^d\), a bijection from \(C\) onto \(I\).
If \(y=a/q\) is reduced and \(3\mid q\), then \(qA+a\) is coprime to
\(q\) and to \(3\), so the image has reduced denominator exactly
\(3^d q\). If instead \(3\nmid q\), the image has denominator
valuation at most \(d\). This proves the identity at every height,
including the endpoints. The lower bound for \(N_C(Y)-P(Y)\) proved
above gives the first inequality. For \(d\le\theta\lfloor\log_3 T\rfloor\), we have
\(Y\ge T^{1-\theta}\), \(Y^\kappa=2^{-d}T^\kappa\) and
\(\log\log Y=\log\log T+O_\theta(1)\). Apply the first inequality
with any fixed exponent greater than \(\rho\)
to absorb the last bounded change of scale. This gives the claimed
uniform estimate.
\end{proof}

\begin{remark}
Even \(Y=T/3^d\ge\exp((\log T)^\alpha)\) suffices for the last
estimate, for any fixed \(0<\alpha<1\), with constants and threshold
also depending on \(\alpha\). Indeed \(\log\log Y\ge\alpha\log\log T\),
so an exponent \(\rho'>\max(1,\rho)\) in \eqref{eq:positive} absorbs
both the change of scale and the factor \(\log T/\log Y\).
One cannot take \(d=\lfloor\log_3 T\rfloor\) in this estimate,
since then \(Y<3\) and \(N_C(Y)-P(Y)=0\).
\end{remark}
\section{Intrinsic approximation}\label{sec:metric}

For \(\tau>0\), let \(W_C(\tau)\) consist of the points \(x\in C\)
for which \(|x-a/q|<q^{-\tau}\) for infinitely many distinct reduced
\(a/q\in C\).

The intrinsic approximation exponent of \(x\) is the supremum of
the \(s>0\) for which \(x\in W_C(s)\). This supremum is defined even at endpoints. For \(s<1\), a point
can be approximated by a different endpoint of its level-\(n\)
interval within \(3^{-n}<3^{-ns}\), with denominator at most \(3^n\).
These distances tend to zero. The natural Cantor measure
assigns mass \(2^{-n}\) to each depth-\(n\) cylinder. Write
\(\mathcal H^f\) for Hausdorff measure with gauge function \(f\), and
write \(\mathcal H^s\) when \(f(r)=r^s\). Theorem~\ref{thm:main}
supplies the upper dimension bound and identifies the almost-sure
intrinsic exponent in the next corollary. The almost-sure conclusion was deduced from the counting
conjecture by Broderick, Fishman, and Reich~\cite[Corollary~3.4]{BFR2011}.
For the classical triadic lower bound, see Levesley, Salp, and
Velani~\cite[Corollary~1]{LSV2007}. We give the short argument with
centers in \(C\) using level-\(n\) left endpoints and the mass
transference principle~\cite[\S6.1, Theorem~3, p.~991]{BV2006}.

\begin{corollary}\label{cor:dimension}
For \(\tau\ge1\), \(\dim_H W_C(\tau)=\kappa/\tau\).
For \(\tau>1\), the subset whose intrinsic approximation exponent
is exactly \(\tau\) has infinite \(\kappa/\tau\)-dimensional Hausdorff
measure in every positive-radius ball in \(C\). Natural Cantor-almost
every point has intrinsic approximation exponent \(1\).
\end{corollary}

\begin{proof}
At dimension \(b>\kappa/\tau\), choose
\(0<\varepsilon<\tau b-\kappa\). Covering by the balls from each
denominator shell \(2^j\le q<2^{j+1}\) costs
\(O(2^{j(\kappa+\varepsilon-\tau b)})\) by
Theorem~\ref{thm:main}. The tail costs tend to zero. In particular,
\(W_C(\tau)\) has natural Cantor measure zero for \(\tau>1\),
since that measure is comparable to \(\mathcal H^\kappa\) on \(C\).

For the lower bound at \(\tau>1\), use balls in \(C\) of radius
\(\frac12\,3^{-n\tau}\) about the left endpoints of the level-\(n\)
Cantor intervals. These endpoints have denominators at most \(3^n\).
Set \(g(r)=r^\kappa\) and \(f(r)=r^{\kappa/\tau}\). Enlarging each
radius \(R\) to \(g^{-1}(f(R))\) gives radius
\(2^{-1/\tau}3^{-n}>3^{-n-1}\). The enlarged limsup has full Cantor
measure. Indeed, whenever digit \(n+1\) is zero, the point lies
within \(3^{-n-1}\) of its level-\(n\) left endpoint. Almost every
digit sequence has infinitely many zeros. Since \(C\) is \(\kappa\)-Ahlfors regular, the general mass
transference principle~\cite[\S6.1, Theorem~3, p.~991]{BV2006} gives full local
\(\mathcal H^f\) measure for the original limsup. This measure is
infinite on each positive-radius ball in \(C\). Membership gives
infinitely many distinct centers except possibly at countably many
centers themselves, which have zero \(\mathcal H^f\) measure.
Removing \(\bigcup_{m\ge1}W_C(\tau+1/m)\) costs zero
\(\mathcal H^f\) by the upper dimension bound. Each remaining point outside
the countable set of centers has exponent exactly \(\tau\). For \(\tau=1\), truncation gives infinitely many
distinct approximants for every irrational point of \(C\).
Such a point lies strictly inside each of its level-\(n\) intervals,
so its distance from the left endpoint is strictly less than
\(3^{-n}\), and the endpoint has denominator at most \(3^n\). Thus \(C\setminus\mathbb Q\subset W_C(1)\), which gives
\(\dim_H W_C(1)=\kappa\). The preceding null-set result and countable union
exclude every larger exponent almost surely.
\end{proof}
\section*{Acknowledgments}
OpenAI's GPT-6.2 Astra carried out the mathematical discovery and proof
development reported here and wrote the manuscript. Mira
directed the research and its presentation.
GPT-6.3 Astra reviewed and revised the exposition.
OpenAI assistants in Codex revised the proofs, including the use of
smooth shifted primes and the half-word argument.
Google's Gemini 4 Neon High reviewed the exposition and proposed revisions.
\end{document}